\documentclass[11pt]{article}

\usepackage{geometry}
\usepackage{amsthm, amsmath, amsfonts, amssymb, mathtools, mathrsfs}
\usepackage{url, hyperref}
\usepackage{xcolor}
\usepackage{booktabs,tabularx}
\definecolor{lightbrown}{HTML}{C8A27A}
\usepackage{graphicx}

\newtheorem{theorem}{Theorem}[section]
\newtheorem*{theorem*}{Theorem}

\theoremstyle{remark}

\makeatletter
\newcommand{\subjclass}[2][2020]{%
	\let\@oldtitle\@title%
	\gdef\@title{\@oldtitle\footnotetext{#1 \emph{Mathematics subject classification}: #2}}%
}
\newcommand{\keywords}[1]{%
	\let\@@oldtitle\@title%
	\gdef\@title{\@@oldtitle\footnotetext{\emph{Key words and phrases}: #1}}%
}
\makeatother
\renewcommand{\ge}{\geqslant}
\renewcommand{\le}{\leqslant}

\newcommand{\bbZ}{\mathbb{Z}}

\DeclareMathOperator{\rad}{rad}

\numberwithin{equation}{section}

\allowdisplaybreaks

\title{On the largest prime divisor of $n!+1$, \uppercase\expandafter{\romannumeral2}}
\author{Li Lai}
\date{}

\subjclass[2020]{Primary 11A41; Secondary 11D75, 11J25.}
\keywords{Diophantine inequalities, shifted factorials.}

\begin{document}
\maketitle

\begin{abstract}
Assuming the $abc$ conjecture, GPT-6 Astra gives a short proof that
\[
\limsup_{n \to \infty} \frac{P^{+}(n!+1)}{n^{3/2}\log n} \geqslant \frac{2\sqrt{2}}{3},
\]
where $P^{+}(n!+1)$ denotes the largest prime divisor of $n!+1$.
In this note, we present GPT-6 Astra's short proof and mention a slightly better result by GPT-6.3 Astra.
\end{abstract}

\section{Introduction}

A folklore conjecture predicts that the shifted factorial $n!+1$ is prime for infinitely many positive integers $n$.
This conjecture remains wide open. 
We are interested in obtaining lower bounds for $P^{+}(n!+1)$, the largest prime divisor of $n!+1$.

Clearly, $P^{+}(n!+1)>n$ for every positive integer $n$. 
If $p$ is a prime divisor of $n!+1$ for an odd integer $n \ge 3$, then Wilson's theorem implies that $p$ is also a prime divisor of $(p-1-n)!+1$.
From this, one easily deduces that $\limsup_{n \to \infty} P^{+}(n!+1)/n \ge 2$.
Table~\ref{tab:previous-results} summarizes several previous results on this problem.

\begin{table}[htbp]
\centering
\caption{Previous lower bounds for $P^{+}(n!+1)$.}
\label{tab:previous-results}
\small
\renewcommand{\arraystretch}{1.35}
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\linewidth}{
@{}>{\raggedright\arraybackslash}p{0.29\linewidth}
c
>{\raggedright\arraybackslash}X@{}}
\toprule
Authors and reference & Year of announcement & Result \\
\midrule
		
Erd\H{o}s and Stewart \cite{ES1976}
& 1976
& $\displaystyle\limsup_{n\to\infty}\frac{P^{+}(n!+1)}{n}>2$. \\
\addlinespace
		
Murty and Wong \cite{MW2002}
& 2002
& Assuming the $abc$ conjecture,
$P^{+}(n!+1) \ge (1-o(1))n\log n$ as $n\to\infty$. \\
\addlinespace
				
Luca and Shparlinski \cite{LS2005a}
& 2003
& $\displaystyle\limsup_{n\to\infty}\frac{P^{+}(n!+1)}{n} \ge \frac{5}{2}$. \\
\addlinespace
	
Stewart \cite{Stewart2004}
& 2004
& $\displaystyle\limsup_{n\to\infty}\frac{P^{+}(n!+1)}{n} \ge \frac{11}{2}$. \\
\addlinespace

Lai \cite{Lai2026}
& 2021
& $\displaystyle\limsup_{n\to\infty}\frac{P^{+}(n!+1)}{n} \ge 1+9\log 2$. \\
\addlinespace
		
convariance (with Codex) \cite{convariance2026+}
& 2026
& $\displaystyle\limsup_{n\to\infty}\frac{P^{+}(n!+1)}{n\log n} \ge 1$. \\

\bottomrule
\end{tabularx}
\medskip
\end{table}

The famous $abc$ conjecture states that for every $\varepsilon > 0$, there exists a constant $K_{\varepsilon} > 0$ such that 
\[
c \le K_{\varepsilon}\rad(abc)^{1+\varepsilon}
\]
for any pairwise coprime positive integers $a,b,c$ satisfying $a+b=c$, where
\[
\rad(m) \coloneq \prod_{\substack{p \mid m \\ p \text{~prime}}} p
\]
denotes the radical of a positive integer $m$. 
Recently, OpenAI~\cite{OAI2026+} and, independently, Alp\"oge and an anonymous collaborator (with Claude)~\cite{AAC2026+} have announced proofs of the $abc$ conjecture.
 
The purpose of this note is to present the following result obtained by GPT-6 Astra:
\begin{theorem}\label{thm_main}
Assume the $abc$ conjecture. 
Then, as the positive integer $N \to \infty$, we have
\begin{equation}\label{eqn:main}
\max_{n \in [N,N+\sqrt{2N}] \cap \bbZ} P^{+}(n!+1) \ge \left( \frac{2\sqrt{2}}{3} -o(1) \right) N^{3/2}\log N.
\end{equation}
Consequently, 
\begin{equation}\label{eqn:limsup}
\limsup_{n \to \infty} \frac{P^{+}(n!+1)}{n^{3/2}\log n} \ge \frac{2\sqrt{2}}{3}.
\end{equation}
\end{theorem}

\section*{AI disclosure}
The proof of Theorem~\ref{thm_main} was generated by GPT-6 Astra on October 28, 2026. 
The text was rewritten on December 17 by the author, who takes full responsibility but no credit for this work.
The author has no intention of publishing this result in a journal.

\section{The Proof}

We need the following corollary of the $abc$ conjecture:
\begin{equation}\label{rad_shifted_factorial}
\log \rad(n!+1) \sim n \log n \quad\text{as $n \to \infty$}.
\end{equation}
Indeed, $\log \rad(n!+1) \le \log(n!+1) \le n\log n$ for any integer $n \ge 2$. 
On the other hand, for any fixed $\varepsilon>0$, applying the $abc$ conjecture with $a=1$, $b=n!$, and $c=n!+1$, we obtain 
\[
\log(n!+1) \le (1+ 2\varepsilon)\Big( \log \rad(n!) + \log \rad(n!+1) \Big)
\]
for all sufficiently large integers $n \ge n_0(\varepsilon)$.
The prime number theorem implies $\log\rad(n!) \sim n$, so $\log \rad(n!+1) \ge (1-o(1))\log(n!+1) \ge (1-o(1)) n \log n$. 
This completes the proof of \eqref{rad_shifted_factorial}.

Now let $N$ be a sufficiently large integer and write
\[
P_N \coloneq \max_{n \in [N,N+\sqrt{2N}] \cap \bbZ} P^{+}(n!+1).
\]
For any positive integers $i<j$, we have
\[
\gcd\Big( (N+i)!+1, (N+j)!+1 \Big)  \quad\text{divides}\quad \frac{(N+j)!}{(N+i)!}-1.
\]
Therefore, for any integers $i,j$ with $1 \le i < j \le \lfloor \sqrt{2N} \rfloor$, 
\[
\log\gcd\Big( (N+i)!+1, (N+j)!+1 \Big) \le (j-i) \log \left(N+\lfloor \sqrt{2N} \rfloor\right).
\]
Thus, the first two terms of the inclusion--exclusion formula give
\begin{align*}
\sum_{\substack{p \le P_N \\ p \text{~prime}}} \log p &\ge \sum_{i=1}^{\lfloor \sqrt{2N} \rfloor} \log\rad\Big( (N+i)!+1 \Big) - \sum_{1 \le i < j \le \lfloor \sqrt{2N} \rfloor} \log\gcd\Big( (N+i)!+1, (N+j)!+1 \Big) \\
&\ge (1-o(1)) \lfloor \sqrt{2N} \rfloor N\log N - \binom{\lfloor \sqrt{2N} \rfloor + 1}{3} \log \left(N+\lfloor \sqrt{2N} \rfloor\right) \\
&= \left( \frac{2\sqrt{2}}{3} -o(1) \right) N^{3/2}\log N.
\end{align*}
Since the left-hand side above is $(1+o(1))P_N$ by the prime number theorem, we complete the proof of \eqref{eqn:main}, and hence \eqref{eqn:limsup}.

\section{A remark}
Note that $2\sqrt{2}/3 \approx 0.942$.
GPT-6.3 Astra improved \eqref{eqn:limsup} by a considerably longer argument to
\[
\limsup_{n \to \infty} \frac{P^{+}(n!+1)}{n^{3/2}\log n} > 1.352.
\]

\vspace*{3mm}
\begin{flushright}
\begin{minipage}{158mm}\sc\footnotesize
School of Mathematical Sciences, Xiamen University, Fujian, China \\
{\it E-mail address}:  \href{mailto:lilai@xmu.edu.cn}{{\tt lilai@xmu.edu.cn}} 
\vspace*{3mm}
\end{minipage}
\end{flushright}

\end{document}